\documentclass[11pt,letterpaper]{article}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern}
\usepackage[scaled=0.93]{helvet}
\usepackage{graphicx,amsmath,amssymb,booktabs,microtype}
\usepackage[letterpaper,hmargin=1in,top=0.94in,bottom=0.94in,headheight=14pt,headsep=16pt,footskip=26pt]{geometry}
\usepackage{xcolor,fancyhdr}
\definecolor{ink}{HTML}{15515A}
\definecolor{muted}{HTML}{42545D}
\usepackage[colorlinks=true,urlcolor=ink,linkcolor=ink,citecolor=ink,
pdfauthor={Joshua Wicoff},pdfsubject={Open Inquiry, preprint v1.0, 28 December 2026},
pdftitle={A lower bound of 44 vertices for cubic matchstick graphs of girth five}]{hyperref}
\fancypagestyle{first}{\fancyhead{}}
\newcommand{\sect}[1]{\par\addvspace{9pt}{\large\sffamily\bfseries\color{ink}#1\par}\nobreak}
\newcommand{\subh}[1]{\par\addvspace{6pt}{\sffamily\bfseries\color{ink}#1\par}\nobreak}

\DeclareMathSizes{10.95}{10.95}{8}{8}
\DeclareMathSizes{12}{12}{9}{8}
\DeclareMathSizes{10}{10}{8}{8}
\DeclareMathSizes{20}{20}{12}{9}
\newcommand{\parthead}[2]{\pdfbookmark[1]{#1}{p#2}\sect{#1}}
\begin{document}
\thispagestyle{first}
\pdfbookmark[1]{A lower bound of 44 vertices for cubic matchstick graphs of girth five}{title}
{\sffamily\bfseries\fontsize{20}{23}\selectfont\color{ink}A lower bound of 44 vertices for cubic\\matchstick graphs of girth five\par}
\vspace{3pt}
{\sffamily\textbf{Joshua Wicoff}\quad Independent Researcher\quad
\href{https://orcid.org/0009-0004-8884-2305}{\small ORCID 0009-0004-8884-2305}\par}
{\color{ink}\rule{\linewidth}{0.65pt}}\par

\textbf{Abstract.} We prove that a cubic matchstick graph of girth at least five has at least 44 vertices. A count in a triangulated disk treats graphs without a two-edge cut. The last possible cut separates two pieces on 20 and 22 vertices. Sharp area estimates force ten pentagons in the smaller piece to be close to minimum area. We show that their boundary directions must then lie in a short interval modulo $60^\circ$, incompatible with three consecutive turns on the outer polygon.

\parthead{1. Problem and conventions}{2}

Place the vertices of a finite nonempty simple graph at distinct points of the Euclidean plane. Draw each edge as a unit segment and require that edges meet only at shared endpoints. Distances between nonadjacent vertices are unrestricted. Straight corners and nonconvex faces are allowed.

Kurz and Mazzuoccolo~[1] obtained a lower bound of 30 for the cubic case of girth five. Winkler, Dinkelacker and Vogel~[2] gave a 54-vertex example and asked in Problem 1 whether a smaller example exists. We narrow the possible minimum orders to 44, 46, 48, 50, 52 and 54. The existence of a graph on 44 vertices remains open here.

\textbf{Theorem.} Every finite nonempty simple cubic graph drawn on distinct points in the Euclidean plane, with straight unit edges meeting only at shared endpoints and no cycles of length three or four, has at least 44 vertices. There is no assumption on nonedge distances, straight corners, convexity or connectivity.

Suppose that a counterexample has at most 43 vertices. Each component is again cubic and has even order by the degree sum. Work in a single connected component of order $v \le 42$, with its inherited drawing. The proof splits according to whether a two-edge cut exists.

\subh{Area and perimeter}

Measure area in units of $T = \sqrt 3/4$ except where stated. Each bounded odd face contributes at least one by Böröczky, Kertész and Makai~[3] (Theorem 1 and its unit-side consequence). The following perturbation handles straight corners. Writing $k$ for the perimeter in unit edges, the polygonal isoperimetric inequality bounds the enclosed area by $U(k) = k \cot(\pi /k)/\sqrt 3$.

To justify the limiting case, write the unit edges by their direction angles. The two closure equations have full rank at a noncollinear closed polygon. For any consecutive equally directed pair, increasing one angle and decreasing the other is tangent to closure, so equality of that pair is a proper tangent hyperplane. Choose a tangent outside all these finitely many hyperplanes and integrate locally by the implicit function theorem. Simplicity is preserved for small perturbations. This is a facewise argument.

For a 2-connected plane subgraph of the component with $v$ vertices, maximum degree three and total deficit $D = 3v - 2e$, write $k$ for its outer length and $b$ for its number of bounded faces. All its face cycles have length at least five. Its bounded faces have total length $L$. Euler's formula gives

\[
b=(v-D)/2+1,\qquad L=3v-D-k.
\]

Each bounded face has at least five edges. If $P$ counts the pentagons, the others have at least six, so $L \ge 5b$ and $L \ge 6b - P$. Thus $v \ge 2k + 10 - 3D$ and $P \ge k + 6 - 2D$. Deficient vertices need not lie on the outside.

Thus $k + 6 - 2D \le P \le U(k)$. For $D = 0, 1, 2$ the inequalities give $k \ge 10, 9, 8$ respectively, giving $v \ge 30, 25, 20$. For the numerical cutoffs, substitute $5 \le k \le 10$ into the following upper estimate. It follows from $\tan x > x + x^3/3$ on $(0,\pi /2)$, obtained by integrating the inequality $1 + \tan^2x > 1 + x^2$.

\[
U(k)<\frac{k}{1.73\,z(1+z^2/3)},\qquad z=\frac{3.14}{k}.\quad U(10)<17.823.
\]

If a bridge exists, contract the components left after deleting all bridges. Each leaf of the resulting tree corresponds to a nonsingleton bridgeless piece of deficit one. It cannot be a singleton because the original graph is cubic. A connected bridgeless simple graph of maximum degree three with at least one edge has no cut vertex, since two branches at such a vertex would each need two incident edges. Two leaves would therefore require at least 50 vertices. The graph is bridgeless and hence 2-connected.

\parthead{2. The simple dual and its outer ring}{16}

Suppose first that there is no two-edge cut. The plane dual $S$ is a simple spherical triangulation. A dual loop or a pair of parallel edges would separate the sphere across one or two primal edges. Cubicity gives triangular dual faces. Each vertex of $S$ has degree at least five, and $S$ has $v/2 + 2 \le 23$ vertices. Delete the vertex corresponding to the unbounded face. Its $k \ge 10$ distinct neighbors form the rim of a triangulated disk $R$. Rim vertices have degree at least four in $R$. The $t = v/2 + 1 - k \le 12$ interior vertices have degree at least five.

\subh{Two facts about triangulated disks}

In any chordless triangulated region with at least two interior vertices, let $H$ be the subgraph induced by its interior vertices. Each rim edge has a triangle with its third vertex inside. Otherwise there would be a chord or an empty triangular region. $H$ is connected. The interior neighbors of each rim vertex form a nonempty path in their rotation order, possibly a single vertex. Consecutive paths overlap at the third vertex of the triangle on their shared rim edge. All remaining interior vertices can reach these paths without going through the rim.

Removing the rim opens only the exterior face of $H$. All bounded faces of $H$ are triangles. A noncut vertex of $H$ incident to its exterior occurs once on the exterior walk, also when it is a leaf. Its neighbors on the region's rim form one consecutive list there. Indeed all incident rim edges lie in the one exterior sector, and consecutive neighbors in that sector are joined by a rim edge because there is no chord. Three or more rim neighbors force a middle one to have degree three in the region. The two triangles on its rim edges already occupy its full inner sector.

Let $\ell$ be the exterior walk length of $H$, with bridge sides counted separately. A rim vertex with $r$ interior neighbors exposes $r - 1$ edge sides of $H$, from the triangles having just that rim vertex on the boundary. These contributions give every exposed side once, so $\ell = \sum (r - 1)$.

We also use the fact that a connected outerplanar graph with at least two vertices has at least two noncut vertices of degree at most two. For a 2-connected block, complete the polygon to a triangulation and use two ears. If there is more than one block, use a nonattachment ear from each of two endblocks, or the leaf of an endblock consisting of a bridge.

\subh{Leaf regions}

If $R$ has any rim chords, they dissect the rim polygon into regions whose adjacency graph is a tree. Choose two leaf regions. Each has a single closing chord and a rim arc of at least two edges. All intermediate rim vertices keep degree at least four in the region. They have no incident chord and no edge can pass through the closing chord. In particular each region contains at least two interior vertices.

In each such region, only the endpoints of the closing chord can have degree three on its rim. By the consecutive-list argument, any noncut exterior vertex of $H$ with three or more rim neighbors must be the third vertex of the triangle on that chord. Indeed a middle neighbor of degree three would have to be a chord endpoint, so one of the two adjacent triangles uses the closing chord. There is at most one such interior vertex.

If the region had at most five interior vertices, each would have to be incident to the exterior of $H$, since a vertex off it could have no rim neighbor and at most four internal neighbors. Thus $H$ would be outerplanar. Its two low-degree noncut vertices would both need at least three rim neighbors to attain degree five, a contradiction. Two leaf regions therefore need at least twelve distinct interior vertices. This also handles a triangular leaf region and chords sharing endpoints.

\subh{The small interior count}

If $t \le 11$, there is no chord of $R$. Each rim vertex has at least two interior neighbors, so $t \ge 2$. The exposure count gives $\ell \ge k \ge 10$. A noncut vertex of $H$ on its exterior has at most two neighbors on the rim of $R$, and hence $H$-degree at least three. A vertex strictly off the exterior has degree at least five within $H$.

\textbf{If $H$ is 2-connected}, it cannot be outerplanar because of the ears. Thus it has at least one vertex strictly inside its exterior cycle and $11 \ge t \ge \ell + 1 \ge k + 1 \ge 11$. Equality throughout forces exactly one interior vertex and a rim of length ten in $H$. No chord of this rim can occur. Otherwise the subpolygon on the side away from the single interior vertex has an ear away from the chord endpoints, giving degree two in $H$. Therefore $H$ is a wheel with ten rim vertices.

\textbf{If $H$ has a cut vertex}, each endblock must have at least six vertices. It cannot be a bridge because its leaf would have degree one. It cannot be outerplanar because a nonattachment ear would have degree at most two. At least one vertex lies strictly inside its boundary cycle. The attachment vertex is on that cycle, since a cut vertex repeats on some face and all bounded faces of $H$ are triangles. An interior vertex thus has all its neighbors in that endblock and needs at least five of them.

Two endblocks of size at least six need at least eleven distinct vertices. Equality forces exactly two six-vertex endblocks sharing one cut vertex, with no other blocks. Each exposed edge side of $H$ is exposed in its own block. Writing $\ell _1$ and $\ell _2$ for the block boundary lengths gives $10 \le k \le \ell \le \ell _1 + \ell _2 \le 5 + 5$. Both boundary lengths are five and $k = \ell = 10$. Each block has one interior vertex. That vertex needs at least five distinct neighbors inside its six-vertex block, so it is adjacent to all five vertices of the boundary cycle. These spokes leave no room for a chord. Each block is a wheel on a five-cycle.

In either case $t = 11$ and $k = 10$. In $S$, the deleted vertex has degree ten and the ten vertices of $R$'s rim have degree five. In the single wheel, each outer vertex of $H$ has degree three in $H$ and two rim neighbors, and the hub has degree ten. In the two-wheel case, each of the eight noncut outer vertices of $H$ has two rim neighbors, and each hub has degree five. Of the twenty edges from $R$'s rim into $H$, four remain at the cut vertex, giving it degree $6 + 4 = 10$.

In each configuration $S$ has twenty vertices of degree five and two of degree ten. The twenty corresponding bounded pentagons have too much area for $U(10) < 18$. We are left with $t = 12$, which forces $v = 42$ and $k = 10$.

\parthead{3. The last simple-dual case}{34}

There are 22 bounded primal faces of total length 116. If $o$ are odd, then $116 \ge 132 - o$, so $o \ge 16$. Also $o$ is even, and $o \le U(10) < 18$. Equality at $o = 16$ forces exactly sixteen pentagons and six hexagons. Every vertex of $S$ other than the deleted one has degree five or six. Rim degrees in $R$ are four or five.

\textbf{A six-vertex interior.} Suppose a leaf of the rim chord dissection contains just six interior vertices. Its six-vertex $H$ cannot be outerplanar. The leaf argument in \S\,2 gives two noncut vertices of degree at most two if it is outerplanar, whereas only the third vertex on the closing chord can have three or more rim neighbors. A vertex strictly off the exterior therefore exists. It has five neighbors, which form a five-cycle around it. This wheel has ten edges and uses all six vertices. Extra edges could only be outside that cycle. With one extra edge $H$ has an exterior walk of length four by Euler, so two vertices must have degree five, but only the hub does. With two extra edges the exterior length is three, forcing three degree-five vertices and a forbidden copy of $K_{3,3}$. No further edges fit. Thus $H$ is precisely the wheel.

\textbf{If $R$ has a chord.} Every leaf of the dissection requires at least six interior vertices. Hence there are exactly two leaves, both as just described, with the remaining regions empty triangles. The region adjacency tree is a path. Write $s$ for the number of chords and $a$ for the number of original rim edges of one leaf. Its wheel has exterior length five and hence exactly $a + 6$ edges to the $a + 1$ rim vertices of the leaf.

If $s = 1$, both chord endpoints already see two original rim edges, the chord, and at least one interior vertex in each leaf. Since their degree in $R$ is at most five, each sees exactly one vertex in each leaf. In either leaf the third vertex on the chord therefore also meets the two next rim vertices on the arc. Those are distinct because $a + 6 \ge 10$, as all five outer wheel vertices need at least two rim neighbors. Four rim neighbors would give degree at least seven, impossible.

If $s \ge 2$, a triangle next to each leaf contains a second chord incident to an endpoint of its closing chord. That endpoint can see just one vertex in the leaf. The third vertex on the closing chord thus sees its endpoints and the next rim vertex along that endpoint's arc and has degree six in $S$. This accounts for at least two of the six hexagons. Each of the $s - 1$ empty triangles uses exactly one original rim edge, so the two leaf arcs together have $10 - (s - 1)$ edges. There are $23 - s$ edges from the rim into the leaf interiors. The sum of degrees on the rim in $R$ exceeds 40 by $20 + 2s + (23 - s) - 40 = s + 3$. Hence at least five more hexagons lie on the rim. This is impossible.

\textbf{If $R$ has no chord.} Now take $H$ for all twelve interior vertices. Every noncut vertex has $H$-degree at least three, and each vertex strictly inside has $H$-degree at least five. The exterior walk length satisfies $\ell \ge 10$. If $H$ is 2-connected its exterior is a cycle. There must be an interior vertex, by the ear property for outerplanar graphs. With just one, the ear argument in \S\,2 forces a wheel of hub degree at least ten. Hence $\ell = 10$ and there are two interior vertices. Each of the ten $R$-rim vertices has exactly two $H$-neighbors. Consequently every vertex of the exterior cycle of $H$ has exactly two rim neighbors, by counting twenty incidences with a maximum of two per vertex. Its $H$-degree is at most four.

With no chord of that ten-cycle, the 23 edges of $H$ (by triangulating the ten-cycle with two interior vertices) include thirteen incident to the two interior vertices, exceeding their combined degree bound of twelve. With a chord, every leaf of the chord dissection contains an interior vertex, since an empty leaf gives a degree-two ear. Both leaves have one interior vertex each. Every endpoint of a leaf chord has two cycle edges, the chord, and a neighbor in that leaf. If the chord is unique, both endpoints have another neighbor in the other leaf. Otherwise at least one endpoint also meets another chord in the adjacent empty triangle. Either gives $H$-degree at least five.

If $H$ has a cut vertex, each endblock needs at least six vertices by \S\,2. There are exactly two endblocks since three would need at least sixteen vertices. The block tree formula $\sum (|B| - 1) = 11$ leaves either sizes six and seven sharing a vertex or two blocks of six joined by a single bridge. Each six-vertex endblock has a strictly interior vertex by \S\,2. The attachment lies on the boundary, so every strictly interior vertex has degree at least five within the block. The wheel argument at the beginning of \S\,3, including the exclusion of extra edges, applies inside the block. A cut vertex has at least two distinct neighbors on $R$'s rim, one in each exterior sector, because each repeated occurrence on the exterior walk opens a separate sector. A sector with no rim edge from the cut vertex would be filled by a triangular face entirely in $H$. The same neighbor cannot occur twice in the rotation.

In the first arrangement the attachment has $H$-degree at least $3 + 2 = 5$ and total degree at least seven. In the second arrangement each attachment has $H$-degree four and can see at most two rim vertices. The two wheels and the bridge give 21 edges. Since all bounded faces of $H$ are triangles, Euler's formula gives $\ell = 3 \times 12 - 3 - 21 = 12$. The rim requires $10 + 12 = 22$ incidences, while the ten outer $H$-vertices can supply at most twenty. This exhausts the simple-dual case.

\parthead{4. A two-edge cut}{44}

Now suppose there is a two-edge cut. There are exactly two connected sides since each component must send at least two edges out. Choose a smallest side over all two-edge cuts. It has no bridge. An internal bridge either remains a bridge in the full graph or separates the two exits, producing a smaller side of a two-edge cut. Thus the smallest side is 2-connected, has deficit two and by \S\,1 has at least twenty vertices. As $3v - 2e = 2$ makes the order of either side even, the only possible splits are $20 + 20$ and $20 + 22$. The larger side cannot have an internal bridge either. A bridge separating its exits would split it into two parts, each a shore of a two-edge cut of the original graph and hence each of order at least twenty.

The identities in \S\,1 force any 20-vertex side to have an eight-cycle outside, enclosing ten pentagons. A 22-vertex side has perimeter eight or nine. Its eleven bounded faces have total length 64 minus that perimeter, so all are pentagons except possibly one hexagon. Neither side can lie inside a bounded face of the other, since each encloses at least ten area units whereas $U(6) = 6$. Each side and the open joining edges are connected in the exterior of the other. The two attachment vertices on each side, called terminals, are therefore on its rim. They are distinct since the internal minimum degree is two.

\subh{Equal arcs on pentagonal pieces}

Consider a side with all bounded faces pentagonal and rim arcs of lengths $j$ and $k' - j$ between terminals, with $k'$ its perimeter. Take two abstract plane copies and connect corresponding terminals with two new edges in the exterior, reflecting one copy if necessary so equal arcs face each other. This auxiliary graph is simple, connected and cubic. Its two exceptional faces have lengths $2j + 2$ and $2(k' - j) + 2$. Both are even. The new edges need not be unit segments.

Froncek, Khorsandi, Musawi and Qiu~[4, Theorem 6.1] show that these lengths are equal. Indeed this is a connected 2-nearly Platonic graph of type $(3|5)$, with more than four faces as required by the definition on p. 660. The theorem applies also to exceptional faces that touch. Thus the 20-vertex side has arc lengths four and four. A 22-vertex side of perimeter nine is impossible because its arcs cannot be equal.

Both joining edges are incident to the outside face of the full drawing. Its boundary follows one rim arc of each piece, while the complementary arcs belong to a single new bounded face. In the $20 + 20$ split the outside length is ten, contradicting the twenty bounded pentagons and $U(10) < 18$. Hence we have a $20 + 22$ split with an eight-cycle on each side. The 22-piece has ten pentagons and a hexagon inside.

Let $p$ be the length of the 22-piece arc on the new bounded face between the pieces. Both joining edges are on that face and the outer face. The outer length is $k = 14 - p$. If $p \ge 4$, then $k \le 10$ and $U(k) < 18$ cannot enclose twenty pentagons. We dispose of $p = 2$ combinatorially, then treat $p = 1$ and $p = 3$ by area.

\begin{center}
\small
\begin{tabular}{@{}cll@{}}
\toprule
$p$ & Outer length $14-p$ & Obstruction\\
\midrule
$1$ & $13$ & Two chains with terminals at unit distance (\S\,5)\\
$2$ & $12$ & A triangular face after capping (\S\,4)\\
$3$ & $11$ & Area and boundary turns (\S\S\,5--7)\\
$4$ or more & At most $10$ & Insufficient area for twenty pentagons\\
\bottomrule
\end{tabular}
\end{center}

\subh{The two-step arc}

For $p = 2$, cap the 22-piece by a new edge across its exterior between the terminals. They are not already adjacent by girth. This auxiliary simple cubic plane graph has no bridge. A two-edge cut through the cap would give a bridge before capping. For any other two-edge cut, the side without the terminals is also a shore of a two-edge cut of the original graph and needs at least twenty vertices. Its complement in the capped piece has at most two vertices, impossible for a shore containing both terminals in a simple cubic graph.

The capped graph has a simple triangulated dual with thirteen vertices. The two new faces give adjacent vertices of degrees seven and three, with all others of degree five or six. Delete the degree-seven vertex to obtain a seven-rim disk. The degree-three vertex now has degree two and is an ear. Remove it too. The remaining disk has a six-cycle rim and five interior vertices. The endpoints of the rim edge exposed by removing the ear have degree at least three, all other rim vertices at least four, and interior vertices at least five.

If there are rim chords, one leaf has neither of those two adjacent exceptional vertices as an intermediate vertex of its rim arc. Indeed, if both are intermediate in leaf arcs, their common edge forces the same leaf. The leaf argument in \S\,2 then requires six interior vertices. Without chords every interior vertex meets the exterior of $H$ since only four others are available. The induced graph $H$ is outerplanar and connected. Two low-degree noncut vertices each need three rim neighbors. A middle neighbor would have to be one of the two adjacent exceptions, forcing the fan to include their common edge. There is only one third vertex on that edge, a contradiction.

\newpage
\parthead{5. Sharp area comparisons}{56}

Here and below angles are in radians. For a positively oriented unit polygon split at two vertices a distance $d$ apart, with chains of $m$ and $n$ edges, define

\[
F(m,x,d)=\frac{m\cot x-d^2\cot(mx)}{\sqrt3},\qquad 0<mx<\pi.
\]

The area in triangle units is at most $F(m,x,d) + F(n,y,d)$. Close each chain with a reverse chord and use signed areas. The two copies of the chord cancel. The formula for one chain uses half-angles $x$ on each unit edge and $\pi - mx$ on the chord. The closed chains need not be simple.

\textbf{Proof of the area estimate.} Give the successive edges of any closed walk positive half-angles $z_i$ summing to $\pi$. Replace a segment of length $L$ by the positively turning circular arc of central angle $2z$ and duration $2z$, traversed at constant speed and allowing the major arc. For a zero chord use a constant path. On the resulting closed curve of period $2\pi$, subtract its mean. By the periodic Wirtinger inequality and Cauchy--Schwarz, signed area is at most half the integral of squared speed. Subtract the signed circular segment added at each edge. With radius $L/(2 \sin z)$ the remaining contribution is $L^2 \cot z / \sqrt 3$ in triangle units. The argument is additive even with overlaps.

Explicitly, for a path $\gamma$ of mean zero and period $2\pi$ the bound uses $2 \,\mathrm{area} \le \Vert \gamma \Vert _2 \Vert \gamma '\Vert _2 \le \Vert \gamma '\Vert _2^2$ in ordinary units. An arc of radius $R$ and duration $2z$ contributes $zR^2$ to the upper bound. Subtracting the signed segment $R^2(2z - \sin(2z))/2$ leaves $L^2 \cot z / 4$ in ordinary units. Dividing by $T$ gives the expression above.

On a chain with parameter $y$, two consecutive unit edges of signed turn $v$ can instead be merged into one chord with half-angle $2y$. The chord has squared length $2 + 2 \cos v$. Add back $2 \sin v / \sqrt 3$ for the signed triangle. The improvement in the upper bound is

\[
D(v)=\frac{2[1-\cos(v-2y)]}{\sqrt3\sin(2y)}.
\]

\textbf{One-step arc.} Here $d = 1$ between the two terminals of the 22-piece. The full boundary consists of the complementary seven edges and a six-edge path through the two joins and the 20-piece. Taking $x = 0.3927$, $y = 0.4488$ gives area below $19.543$, impossible.

\textbf{Three-step arc.} Write $d$ for the distance between the two terminals of the 22-piece. That piece alone has chains five and three. Take $x = 0.3443$ on the five and $y=0.1336$ on the three. Their sum of $F$ terms decreases with $d^2$ and is below 10 at $d = 2.9292$. Hence $d < 2.9292$. The full exterior has chains five and six. Keep $x$ and take $y = 0.3237$ on the six. This sum increases with $d^2$ and is below $21.0574$ at that cutoff. The face between the pieces is a nine-gon. Together with the twenty pentagons it forces area at least 21.

The six-edge chain on the positive full boundary contains the four-edge exterior arc of the 20-piece between the two joining edges. Apply the merge estimate separately to each of its three internal turns $v$. Each has $D(v) < 0.0574$. Here $2y = 0.6474$ and $D(2y \pm 0.25) > 0.0595$. By monotonicity in the distance to the nearest multiple of $2\pi$, $v - 2y$ is within 0.25 of such a multiple. Since $-\pi < v < \pi$, that multiple must be zero. Hence

\[
0.3974 < v < 0.8974.
\]

We will show that these four edges cannot have such turns. The total excess of the ten pentagons of the 20-piece over their minimum areas is less than $0.0574 T < 0.025$ in ordinary Euclidean units.

\newpage
\parthead{6. A pentagon near its minimum area}{69}

\textbf{Lemma.} Let a simple unit pentagon have ordinary area $T + E$, with $0 \le E < 0.025$. Some diagonal has length $\delta \le E/0.176$. The segment need not be internal.

Triangulate, reinserting any removed straight corner by splitting its triangle. The two ears have respective base lengths $a,b$, with $0 \le a \le b \le 2$. The remaining triangle has sides $a,b,1$. Write $f(s) = s\sqrt{4 - s^2}/4$. Then $T + E = f(a) + f(b) + \Delta (a,b,1)$, where $\Delta$ is the ordinary triangle area.

\[
4\Delta(a,b,1)=\sqrt{4a^2-(a^2+1-b^2)^2}.
\]

If $a \le 0.15$ then $1 - a \le b \le 1 + a$ and $f$ is increasing there. The function $f(a) + f(1 - a)$ is concave on $[0,0.15]$, starts at $T$ and ends above $T + 0.176 \times 0.15$. This proves the claim with $\delta = a$.

If both $a$ and $b$ are in $[0.15,1.99]$, temporarily drop their ordering. At fixed $a$ the area is concave in $b^2$ because each varying term is the square root of a nonnegative concave quadratic, times a constant. Minimize at an interval endpoint. On a triangle-degeneration line the sum $f(a) + f(b)$ is concave along the line. On a box edge the same concavity in the other squared variable applies. Hence the minimum is at a box corner or where the box meets a degeneration line. Up to exchange the possibilities are $(0.15,0.85)$, $(0.15,1.15)$, $(0.99,1.99)$ and $(1.99,1.99)$. The first three exceed $T + 0.025$ from $f$ alone. In the last case the central triangle alone has area above 0.9. This range is impossible.

Finally let $b \ge 1.99$. Name the base $BD$, its ear tip $C$ and the opposite triangle vertex $Z$, choosing $B$ so that $BZ = 1$, $DZ = a$. If $a \ge \sqrt 3$ the projection of $BZ$ on $BD$ has length $x = (1 + b^2 - a^2)/(2b)$ between zero and 0.51. Thus $\Delta > 0.8$, impossible. Otherwise $b - 1 \le a \le \sqrt 3$ gives $f(a) \ge T - (2 - b)$. Indeed $f \ge T$ on $[1,\sqrt 3]$ and the derivative is below one on $[0.99,1]$. For $1.99 \le b < 2$ we have $(2 - b)/f(b) = 4\sqrt{2 - b}/(b\sqrt {2 + b}) < 0.11$. Thus $2 - b \le 0.11 f(b)$ even at $b = 2$, and $E \ge 0.89 f(b) + \Delta$.

Both unit segments $BC$ and $BZ$ have positive projection on $BD$. Each endpoint lies within $\sqrt 2$ times its perpendicular height of the point one unit from $B$ on the ray $BD$. Indeed for projection $u \ge 0$ its squared distance is $2(1 - u) \le 2(1 - u^2)$. Hence the diagonal $CZ$ has length at most $(2\sqrt 2/b)[f(b) + \Delta ] \le 2E$. This proves the lemma in all cases.

\parthead{7. Directions forced by ten almost minimal pentagons}{77}

Pick one diagonal per pentagon from the lemma. Their total length $S$ is less than $0.025/0.176 < 0.143$. Split each positively oriented pentagon into two closed directed walks along that diagonal, one using two unit edges, the other three. Their signed areas add to the original even for an external diagonal. Work with these twenty walks as separate nodes. Join two nodes for every original interior unit edge on which their traversals oppose one another. Treat the walks as formal edge lists. No new incidences are introduced at crossings or across diagonals.

\textbf{All eight outside edges belong to one component of this auxiliary graph.} In each component cancel the two copies of each interior unit edge. The remaining directed segments balance at every vertex, hence decompose into closed walks. If $b_i$ is the number of surviving original boundary edges and $s_i$ the sum of the new segment lengths there, the component's signed area is at most $(b_i + s_i)^2/(4\pi )$ in ordinary units. Apply the signed isoperimetric inequality to each closed walk, or repeat the mean-zero proof at constant speed, and sum. This argument allows negative signed areas and coincident diagonals with multiplicity.

\newpage
Now $\sum b_i = 8$ and $\sum s_i = 2S < 0.30$. If two or more components have a positive $b_i$, the greatest possible sum of squared perimeters is bounded by $7.3^2 + 1$, by concentrating the eight integers as $7 + 1$ and the added length on a largest part. But $(7.3^2 + 1)/(4\pi ) < 10T$. This contradicts the total area of the piece. Components having no outside edge cause no exception.

\subh{Controlling the spread of directions}
Compare line directions modulo $\pi /3$. At a two-edge node the sum of the two unit vectors has length $\delta$. Their angle differs from $\pi$ by $2 \arcsin(\delta /2) \le 1.01\delta$ by the derivative bound $1/\sqrt{1 - 0.15^2/4} < 1.01$. At a three-edge node any pair of unit vectors has sum of length in $[1 - \delta ,1 + \delta ]$ because the total sum has length $\delta$. The angle between the pair differs from $2\pi /3$ by at most $1.23\delta$, by the derivative bound $2/\sqrt{4 - 1.15^2} < 1.23$ for $2 \arccos(s/2)$. All $\delta$ are below 0.15. Hence any two unit-edge directions within one node differ modulo $\pi /3$ by at most the corresponding bound. Reversing a common interior edge preserves its class.

Choose a spanning tree of the component containing the exterior edges. Lift its directions to real representatives modulo $\pi /3$, starting at one incidence and aligning each child with the parent's shared edge. Within a node of bound $c$ choose the nearest lifts to the entry direction. All such lifts differ pairwise by at most $c$, because the difference is at most $2c$ before reducing and $3c < \pi /3$. The same bound holds for the root with an arbitrary entry. Along a simple tree path each node occurs at most once. Even when both nodes from the same pentagon are on that path, their combined contribution is at most $(1.01 + 1.23)\delta$. The range of all lifted exterior directions is therefore at most $(1.01 + 1.23) S < 0.32$.

Traverse the four consecutive exterior edges of the 20-piece along the positive full boundary. Consecutive lifted directions differ by the signed turn modulo $\pi /3$. Each turn lies in $(0.3974,0.8974)$, so the only possible lifted difference in $[-0.32,0.32]$ is $v - \pi /3$, strictly below $-0.149$. The three differences together are less than $-0.447$, contradicting the range below 0.32.

This excludes the last two-edge cut and proves the theorem. With the known example at 54, the remaining possible minimum orders are 44, 46, 48, 50, 52 and 54.

\parthead{Appendix. Numerical inequalities}{85}

The following reproducible integer checks enclose the arc expressions in \S\,5 and endpoint estimates in \S\S\,6--7. The first three upward bounds in ten-millionths are 195429362, 99992134 and 210572763. The series use the alternating Taylor bounds for sine through terms of degrees 21 and 23, and cosine through degrees 22 and 24. Each truncated polynomial loses less than 15 grid units from termwise rounding. The program checks numerical inequalities only. It is independent of graph generation.

{\fontsize{8.2}{8.4}\selectfont
\begin{verbatim}
// Run with BigInt (ES2020). Each bound uses exact integers.
const ok = v => { if (!v) throw Error("failed bound"); };
const N = 10n**18n, rt = 1732050807568877293n;
ok(rt*rt<3n*N*N && (rt+1n)**2n>3n*N*N);
const ceil = (a,b) => (a+b-1n)/b;
// x in units of 1/N. Taylor brackets through terms 23/24,
// removing the last term on one side, outward rounding by 15.
function sc(x){
  ok(0n<x && x<3n*N);
  let s=0n,c=0n,p=N,d=1n,sm,cm;
  for(let j=0n;j<=24n;j++){
    if(j){p*=x;d*=N*j;}
    const v= ((j/2n)%2n ? -1n:1n)*(p/d);
    if(j%2n) s+=v; else c+=v;
    if(j===22n){sm=s;cm=c;}
  }
  const sl=s-15n,sh=sm+15n,cl=cm-15n,ch=c+15n;
  ok(sl>0n && sh>=sl && ch>=cl);
  return [sl,sh,cl,ch];
}
function cot(x){
  const [sl,sh,cl,ch]=sc(x);
  return [cl>=0n?N*cl/sh:-ceil(-N*cl,sl),
          ch>=0n?ceil(N*ch,sl):-((-N*ch)/sh)];
}
const out=[];
function cap(m,x,n,y,d,sign,top){
  x*=N/10000n; y*=N/10000n;
  const a=m*cot(x)[1]+n*cot(y)[1];
  const [l,r]=cot(m*x),[u,v]=cot(n*y);
  ok(sign===1n?r+v<0n:l+u>0n);
  // d is the cutoff distance in units of 1/10000.
  const num=a*10n**8n-(l+u)*d*d;
  const bound=ceil(num*10n**7n,rt*10n**8n);
  ok(bound<top);out.push(String(bound));
}
cap(7n,3927n,6n,4488n,10000n,1n,195430000n);
cap(5n,3443n,3n,1336n,29292n,-1n,100000000n);
cap(5n,3443n,6n,3237n,29292n,1n,210574000n);
const z=N/10000n;
const loss=2n*(N-sc(2500n*z)[3])*N;
ok(loss*10000n > 595n*(rt+1n)*sc(6474n*z)[1]);
ok(574n*(rt+1n)<1000n*N);
ok(730n**2n+100n**2n < 10n*314n*173n);
ok(224n*25n<32n*176n);
// f(a) in millionths, a in hundredths
function checkF(a,b){ok(a*a*(40000n-a*a)*625n >= b*b);}
checkF(15n,74788n); checkF(85n,384700n);
checkF(99n,430000n);checkF(199n,99000n);
ok(74788n+384700n-433013n>26400n);
ok(4n*433013n*N>1000000n*(rt+1n));
console.log(out);
\end{verbatim}
}
\parthead{References}{refs}
\begingroup\small
[1] S. Kurz and G. Mazzuoccolo. \emph{3-regular matchstick graphs with given girth}. See \S\,4, p.~15. \href{https://arxiv.org/abs/1401.4360}{arXiv:1401.4360}.

[2] M. Winkler, P. Dinkelacker and S. Vogel. \emph{A 3-regular matchstick graph of girth 5 consisting of 54 vertices}. Problem 1, revised November 2019. \href{https://arxiv.org/abs/1903.04304v2}{arXiv:1903.04304v2}.

[3] K. Böröczky, G. Kertész and E. Makai, Jr. \href{https://users.renyi.hu/~makai/boke.pdf}{\emph{The minimum area of a simple polygon with given side lengths}}. Theorem 1 and the consequence for equal sides, p.~2.

[4] D. Froncek, M. R. Khorsandi, S. R. Musawi and J. Qiu. \href{https://www.ejgta.org/index.php/ejgta/article/download/1414/pdf_247}{\emph{On families of 2-nearly Platonic graphs}}. Electronic Journal of Graph Theory and Applications 10 (2) (2022), 659--684. See Theorem~6.1.
\endgroup

\subh{Authorship, review and reproducibility}
\begingroup\small
Joshua Wicoff directed the project and managed publication. OpenAI ChatGPT and Codex systems developed the arguments, wrote and ran the numerical checks, and drafted this manuscript. The work is primarily AI-generated. The internal AI reviewer knew the earlier cases and examined the order-42 extension, including a separate calculation of the numerical bounds. There has been no human mathematical verification or external peer review.

The \href{https://joshuawicoff.com/cubic-matchstick/}{project page} provides the source and a runnable copy of the appendix. Run \texttt{node check.mjs} with a BigInt-capable Node.js installation. The text is licensed under \href{https://creativecommons.org/licenses/by/4.0/}{CC BY 4.0}. The original code is available under the MIT license included in the verification package.
\endgroup
\end{document}